\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\SC}{\operatorname{SC}}
\newcommand{\comp}{\operatorname{comp}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Fertility sets of consecutive-pattern stack-sorting maps}
\hypersetup{pdftitle={Fertility sets of consecutive-pattern stack-sorting maps},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
For $\sigma \in \{213, 231\}$, let $\SC_\sigma$ be the Defant--Zheng consecutive-pattern-avoiding stack-sorting map on the symmetric group $S_n$, and let $A_n^\sigma = \{|\SC_\sigma^{-1}(\pi)| : \pi \in S_n\}$ be its set of fertility numbers at length~$n$. Kemeklis conjectured that $\{1, 2, \dots, 2^{n-3}\} \subseteq A_n^\sigma$ for all $n \ge 3$. We prove that this inclusion holds if and only if $n \le 8$. At $n = 9$ the value $55$ is absent (as previously observed by exhaustive computation), and for every $n \ge 10$ the value $2^{n-3} - 5$ is the largest integer at most $2^{n-3}$ outside $A_n^\sigma$, whereas $2^{n-3} - d \in A_n^\sigma$ for $0 \le d \le 4$. We also show that for all $n \ge 3$, every element of $A_n^\sigma$ is either at most $2^{n-3}$ or equal to $2^{n-2}$. All results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Defant and Zheng~\cite{dz} introduced the consecutive-pattern-avoiding stack-sorting map $\SC_\sigma$ on $S_n$ for a pattern $\sigma \in S_3$. Given an input permutation $\tau = \tau_1 \cdots \tau_n$, the machine reads the entries from left to right and maintains a stack read from top to bottom. When the next input entry is $x$, if placing $x$ on top of the stack would make the top three entries have consecutive relative order $\sigma$, then the current top of the stack is popped to the output and $x$ is tested again; otherwise $x$ is pushed onto the stack. Once the input is exhausted, the remaining stack is popped from top to bottom to the output. The \emph{fertility} of $\pi \in S_n$ under $\SC_\sigma$ is $|\SC_\sigma^{-1}(\pi)|$, and the fertility set at length~$n$ is
\[
A_n^\sigma = \{|\SC_\sigma^{-1}(\pi)| : \pi \in S_n\}.
\]

Kemeklis~\cite{ke} proved that for every $\sigma \in S_3$, every positive integer is a fertility number of $\SC_\sigma$ when the permutation length~$n$ is allowed to vary (resolving Conjecture~8.3 of~\cite{dz}). After a computer check of all permutations of length at most~$8$, Kemeklis raised the following fixed-length conjecture~\cite[Conjecture~4.1]{ke}: for $\sigma \in \{213, 231\}$ and $n \ge 3$,
\[
\{1, 2, \dots, 2^{n-3}\} \subseteq A_n^\sigma.
\]
In October 2026, Aurantium~\cite{au} reported an exhaustive Python enumeration of $S_9$ showing that $A_9^\sigma = \{0, 128\} \cup (\{1, \dots, 64\} \setminus \{55\})$, which refutes Conjecture~4.1 at $n = 9$; that note does not treat $n \ge 10$, does not establish the threshold $n \le 8$, and does not include a formal proof.

In this note we settle the fixed-length question for all~$n$.

\begin{theorem}\label{thm:main}
Let $n \ge 3$ and $\sigma \in \{213, 231\}$.
\begin{enumerate}
\item[(a)] For every $\pi \in S_n$, either $|\SC_\sigma^{-1}(\pi)| \le 2^{n-3}$ or $|\SC_\sigma^{-1}(\pi)| = 2^{n-2}$.
\item[(b)] We have $\{1, 2, \dots, 2^{n-3}\} \subseteq A_n^\sigma$ if and only if $n \le 8$.
\item[(c)] For every $n \ge 10$, the largest integer at most $2^{n-3}$ that does not lie in $A_n^\sigma$ is $2^{n-3} - 5$.
\end{enumerate}
\end{theorem}

Let $\comp(\pi) = (n+1-\pi_1)\cdots(n+1-\pi_n)$ be the complement of $\pi \in S_n$. Since $\comp$ reverses all inequalities, placing $x$ on top of $a, b$ forms a $231$ pattern ($b < x < a$) if and only if placing $\comp(x)$ on top of $\comp(a), \comp(b)$ forms a $213$ pattern ($\comp(a) < \comp(x) < \comp(b)$). Hence $\SC_{231}(\comp(\tau)) = \comp(\SC_{213}(\tau))$ for all $\tau \in S_n$ (see~\cite[Theorem~3.5]{ke}), and therefore $A_n^{231} = A_n^{213}$ (cf.~\cite[Corollary~3.6]{ke}). Throughout the rest of the paper we work with $\sigma = 213$.

The key observation is that under $\SC_{213}$, each input entry triggers at most one pop. This yields a two-term recursion for the fertility of a word $p$ in terms of $p$ without its first letter and $p$ without its last letter. From this recursion we obtain a subadditivity inequality $f(p) \le f(p') + f(p'')$, which immediately gives part~(a) and allows us to classify all words with fertility at least $2^{n-3} - 5$ by induction from a finite kernel-verified base case at $n = 10$.

\section{One-pop property and a two-term recursion}
Because $\SC_{213}$ depends only on pairwise comparisons, we apply it to any word $w = w_0 w_1 \cdots w_{n-1}$ of $n$ distinct nonnegative integers, indexing from~$0$. A pop occurs when the next input entry $x$ and the top two stack entries $a, b$ (with $a$ on top) satisfy $a < x < b$; then $a$ is sent to the output and $x$ is tested again.

\begin{lemma}\label{lem:onepop}
Under $\SC_{213}$, each input entry triggers at most one pop. Consequently, for any word of length at least~$3$ and distinct letters $r, x, y$,
\begin{equation}\label{eq:sc}
\SC_{213}(r, x, y, \tau) =
\begin{cases}
x \, \SC_{213}(r, y, \tau) & \text{if } x < y < r,\\
\SC_{213}(x, y, \tau) \, r & \text{otherwise.}
\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Suppose $x$ pops $a$ from a stack $a, b, s$ (top first). Then $a < x < b$. After popping $a$, the stack is $b, s$. If $s$ is empty, $x$ is pushed. If $s = c, s'$, then $x < b$ prevents $b < x < c$, so $x$ cannot pop $b$ and is pushed onto $b, s$. Thus each input entry either increases the stack height by~$1$ or leaves it unchanged.

For $\tau_0 = r$, $\tau_1 = x$, $\tau_2 = y$, the first two entries are pushed, leaving stack $x, r$. If $x < y < r$, then $y$ pops $x$ to the output and is pushed onto $r$, giving stack $y, r$; from this point on the machine runs identically to $\SC_{213}(r, y, \tau)$, so the output is $x \, \SC_{213}(r, y, \tau)$. Otherwise $y$ is pushed onto $x, r$, giving stack $y, x, r$. Because the stack height never decreases while processing the remaining input $\tau$, at least two entries remain above $r$ throughout the input phase, so $r$ never participates in a pop and is flushed last. Hence the output is $\SC_{213}(x, y, \tau) \, r$.
\end{proof}

By induction using~\eqref{eq:sc}, for every nonempty word $r \tau$ the last letter of $\SC_{213}(r \tau)$ is $r$. Moreover, for every word $r x \tau$ of length at least~$2$, the letter $x$ appears either first or second-to-last in $\SC_{213}(r x \tau)$: for length~$2$ we have $\SC_{213}(r, x) = x r$, and for length at least~$3$ the two branches of~\eqref{eq:sc} put $x$ either at the front or immediately before $r$.

For a word $p = p_0 p_1 \cdots p_{n-1}$ of $n \ge 2$ distinct letters, let
\[
A(p) = \{\tau : \SC_{213}(\tau) = p,\ \tau_1 = p_0,\ p_0 \ne p_{n-2}\}, \qquad
B(p) = \{\tau : \SC_{213}(\tau) = p,\ \tau_1 = p_{n-2}\},
\]
and put $a(p) = |A(p)|$, $b(p) = |B(p)|$, and $f(p) = a(p) + b(p)$. Since $A(p)$ and $B(p)$ are disjoint and their union is $\SC_{213}^{-1}(p)$, we have $f(p) = |\SC_{213}^{-1}(p)|$. Write $p' = p_1 \cdots p_{n-1}$ for $p$ without its first letter and $p'' = p_0 \cdots p_{n-2}$ for $p$ without its last letter. We use Iverson brackets $[P] \in \{0, 1\}$.

\begin{proposition}\label{prop:rec}
For $n = 2$, $(a(p), b(p)) = (0, 1)$. For $n \ge 3$, writing $q = p_{n-3}$, $s = p_{n-2}$, and $r = p_{n-1}$,
\begin{align}
a(p) &= [p_0 < p_1 < r]\, a(p') + [p_0 < s < r]\, b(p'), \label{eq:a}\\
b(p) &= [\neg(s < p_0 < r)]\, a(p'') + [\neg(s < q < r)]\, b(p''). \label{eq:b}
\end{align}
In particular, $b(p) \le f(p'')$ and $f(p) \le f(p') + f(p'')$.
\end{proposition}
\begin{proof}
For $n = 2$, $p = s r$ has the unique preimage $r s$, and $p_0 = s = p_{n-2}$, so $A(p) = \emptyset$ and $B(p) = \{r s\}$.

Now let $n \ge 3$, so $p_0 \ne s$. Let $\tau = r' x y \tau'''$ be a preimage of $p$.

If $\tau \in A(p)$, then $x = p_0$. The second branch of~\eqref{eq:sc} would place $x$ second-to-last in the output, contradicting $p_0 \ne s$. Hence the first branch must occur: $p_0 < y < r'$ and $\SC_{213}(r' y \tau''') = p'$. Since the last letter of $p'$ is $r$, we have $r' = r$. Thus inserting $p_0$ as the second letter gives a bijection from the preimages $r y \tau'''$ of $p'$ satisfying $p_0 < y < r$ onto $A(p)$. Since $r y \tau''' \in A(p')$ has $y = p_1$ and $r y \tau''' \in B(p')$ has $y = s$, taking cardinalities gives~\eqref{eq:a}.

If $\tau \in B(p)$, then $x = s$. The first branch of~\eqref{eq:sc} would place $s$ first in the output, contradicting $p_0 \ne s$. Hence the second branch must occur: $\neg(s < y < r')$, $r' = r$, and $\SC_{213}(s y \tau''') = p''$. Prepending $r$ therefore gives a bijection from the preimages $s y \tau'''$ of $p''$ satisfying $\neg(s < y < r)$ onto $B(p)$. Since $s y \tau''' \in A(p'')$ has $y = p_0$ and $s y \tau''' \in B(p'')$ has $y = q$, taking cardinalities gives~\eqref{eq:b}.
\end{proof}

\section{Upper bound and classification of large fertilities}
We say that a word $p = p_0 \cdots p_{n-1}$ is \emph{increasing} if $p_0 < p_1 < \cdots < p_{n-1}$.

\begin{lemma}\label{lem:basic}
Let $p = p_0 \cdots p_{n-1}$ be a word of $n \ge 3$ distinct letters.
\begin{enumerate}
\item[(a)] If $p$ is increasing, then $(a(p), b(p)) = (2^{n-3}, 2^{n-3})$ and $f(p) = 2^{n-2}$.
\item[(b)] If $p''$ is increasing and $p_{n-2} > p_{n-1}$, then $(a(p), b(p)) = (0, 2^{n-3})$ and $f(p) = 2^{n-3}$.
\item[(c)] If $p$ is not increasing, then $f(p) \le 2^{n-3}$.
\item[(d)] If $n \ge 4$, $p'$ is increasing, and $p_0 > p_1$, then $f(p) \le 2^{n-3} - 1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts~(a) and~(b) follow directly by induction on $n \ge 3$ from~\eqref{eq:a} and~\eqref{eq:b}: in~(a) every inequality in~\eqref{eq:a} holds and both inequalities in~\eqref{eq:b} fail (as $p_0 < s$ and $q < s$), while in~(b) $s > r$ makes both terms in~\eqref{eq:a} vanish and keeps both terms in~\eqref{eq:b}.

For~(c), when $n = 3$ and $p$ is not increasing, $p_0 < p_1 < p_2$ fails, so $a(p) = 0$ and $b(p) \le 1 = 2^0$. For $n \ge 4$, if $p''$ is increasing then $p_{n-2} > p_{n-1}$ and~(b) gives $f(p) = 2^{n-3}$. Otherwise $f(p'') \le 2^{n-4}$ by induction. If $p'$ is also not increasing, then $f(p') \le 2^{n-4}$ by induction and $f(p) \le f(p') + f(p'') \le 2^{n-3}$. If $p'$ is increasing, then $p_0 > p_1$, so the first term of~\eqref{eq:a} vanishes and $a(p) \le b(p') = 2^{n-4}$ by~(a); since $b(p) \le f(p'') \le 2^{n-4}$, again $f(p) \le 2^{n-3}$.

For~(d), when $n = 4$ we have $p_1 < p_2 < p_3$ and $p_0 > p_1$. Checking the relative position of $p_0$ gives $f(p) \le 1 = 2^1 - 1$: if $p_0 > p_2$ then $a(p) = 0$ and $b(p) \le f(p'') \le 1$; if $p_1 < p_0 < p_2$ then $a(p) = b(p') = 1$ while $p'' = p_0 p_1 p_2$ has $a(p'') = 0$ and $b(p'') = [\neg(p_1 < p_0 < p_2)] = 0$, so $b(p) = 0$. For $n \ge 5$, $(p'')'$ is increasing and $p_0 > p_1$, so by induction $f(p'') \le 2^{n-4} - 1$. Meanwhile $p_0 > p_1$ gives $a(p) \le b(p') = 2^{n-4}$, so $f(p) = a(p) + b(p) \le 2^{n-4} + f(p'') \le 2^{n-3} - 1$.
\end{proof}

Note that Lemma~\ref{lem:basic}(a) and~(c) already prove Theorem~\ref{thm:main}(a).

To classify the words of length $n \ge 10$ with $f(p) \ge 2^{n-3} - 5$, we define two classes of words.
Let $X$ be the set of words $p = p_0 \cdots p_{n-1}$ ($n \ge 4$) such that $p_0 < \cdots < p_{n-3}$ and $p_{n-4} < p_{n-2} < p_{n-1} < p_{n-3}$.
Let $Q$ be the set of words $p = p_0 \cdots p_{n-1}$ ($n \ge 5$) satisfying
\begin{align*}
p_0 < p_1,\quad p_0 < p_{n-2},\quad p_1 < p_{n-1},\quad p_{n-2} < p_{n-1},\quad
\neg(p_{n-2} < p_{n-3} < p_{n-1}),
\end{align*}
such that $p''$ is either increasing up to a final descent ($p_0 < \cdots < p_{n-3}$ and $p_{n-3} > p_{n-2}$) or lies in $X$.

\begin{lemma}\label{lem:XQ}
\begin{enumerate}
\item[(a)] If $p \in X$ has length $n \ge 4$, then $f(p) = 2^{n-3}$.
\item[(b)] If $p \in Q$ has length $n \ge 5$, then $f(p) = f(p') + 2^{n-4}$.
\item[(c)] If $p' \in Q$ and $p_0 < p_1$, then $p \in Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(a), at $n = 4$ the word $p$ has relative order $1423$, and direct evaluation of~\eqref{eq:a}--\eqref{eq:b} gives $f(1423) = 2$. For $n \ge 5$, we have $p' \in X$, so $f(p') = 2^{n-4}$ by induction, and $p''$ is increasing up to its last descent $p_{n-3} > p_{n-2}$, so $f(p'') = 2^{n-4}$ by Lemma~\ref{lem:basic}(b). Moreover $p_0 < p_1 < p_{n-1}$, $p_0 < p_{n-2} < p_{n-1}$, $p_{n-2} > p_0$, and $p_{n-3} > p_{n-1}$, so every bracket in~\eqref{eq:a}--\eqref{eq:b} equals~$1$; thus $f(p) = f(p') + f(p'') = 2^{n-3}$.

For~(b), the inequalities defining $Q$ imply that all four brackets in~\eqref{eq:a}--\eqref{eq:b} equal~$1$ (note $p_0 < p_{n-2}$ gives $\neg(p_{n-2} < p_0 < p_{n-1})$). Hence $f(p) = f(p') + f(p'')$. By Lemma~\ref{lem:basic}(b) and part~(a), $f(p'') = 2^{n-4}$.

For~(c), prepending $p_0 < p_1$ to $p' \in Q$ preserves all inequalities (since $p_0 < p_1 < p_{n-2}$ and $p_1 < p_2 < p_{n-1}$ follow from $p' \in Q$) and preserves both options for $p''$.
\end{proof}

Next we handle the finite base cases $n = 9$ and $n = 10$ by a pruned recursive enumeration. For a word $p$ of distinct letters, let $\operatorname{std}(p)$ be its standardization on $\{0, 1, \dots, n-1\}$.

\begin{lemma}\label{lem:prune}
Let $D \ge 0$ and let $p$ be a word of $n + 1 \ge 1$ distinct letters. If $2^{n+1} \le 8(f(p) + D)$, then $2^n \le 8(f(p') + D)$.
\end{lemma}
\begin{proof}
For $n \le 2$, $f(p') = 1$ and $2^n \le 8$. For $n \ge 3$, if $p''$ is not increasing then $f(p'') \le 2^{n-3}$ by Lemma~\ref{lem:basic}(c), so $f(p) \le f(p') + 2^{n-3}$ gives $2^{n-2} - D \le f(p') + 2^{n-3}$, i.e., $2^{n-3} \le f(p') + D$. If $p''$ is increasing, then $(p')''$ is increasing, so Lemma~\ref{lem:basic}(a) or~(b) yields $f(p') \ge 2^{n-3} \ge 2^{n-3} - D$.
\end{proof}

For fixed $D$, define $S_D(0) = \{\emptyset\}$ and, for $n \ge 0$, let $S_D(n+1)$ be the set of all standardized words of length $n+1$ obtained by prepending a rank $v \in \{0, \dots, n\}$ to a word in $S_D(n)$ (incrementing entries $\ge v$) and keeping those with $2^{n+1} \le 8(f(p) + D)$. By Lemma~\ref{lem:prune} and induction, every word $p$ of length~$n$ with $2^n \le 8(f(p) + D)$ has $\operatorname{std}(p) \in S_D(n)$.

\begin{proposition}\label{prop:base}
\begin{enumerate}
\item[(a)] At $D = 9$, the list $S_9(9)$ has $43$ words (with $|S_9(5)| = 120$, $|S_9(6)| = 720$, $|S_9(7)| = 141$, $|S_9(8)| = 48$), and none has fertility $55$. Hence $55 \notin A_9^{213}$.
\item[(b)] At $D = 5$, the list $S_5(10)$ has $25$ words (with $|S_5(5)| = 120$, $|S_5(6)| = 96$, $|S_5(7)| = 35$, $|S_5(8)| = 28$, $|S_5(9)| = 26$). Every non-increasing word $p \in S_5(10)$ satisfies $f(p) \ne 123$, and either $p'$ is increasing, or $p''$ is increasing, or $p \in Q$.
\end{enumerate}
\end{proposition}
\begin{proof}
Both statements are finite checks over $S_D(n)$ evaluated by the Lean kernel via \texttt{decide +kernel} (see Section~\ref{sec:formal}).
\end{proof}

\begin{lemma}\label{lem:second}
For every $n \ge 10$, if $p = p_0 \cdots p_{n-1}$ has distinct letters with $p_0 < p_1 > p_2 < p_3 < \cdots < p_{n-1}$, then $f(p) \le 2^{n-3} - 6$.
\end{lemma}
\begin{proof}
At $n = 10$, $p$ is not increasing, $p'$ is not increasing, $p''$ is not increasing, and $p \notin Q$ (since $p''$ has a descent at $p_1 > p_2$ and $n = 10 > 5$). By Proposition~\ref{prop:base}(b), $f(p) < 128 - 5$, so $f(p) \le 2^7 - 6$. For $n \ge 11$, the word $p''$ satisfies the same hypothesis at length $n - 1$, so $f(p'') \le 2^{n-4} - 6$ by induction, while $p'$ satisfies Lemma~\ref{lem:basic}(d), giving $f(p') \le 2^{n-4} - 1$. Hence $f(p) \le f(p') + f(p'') \le 2^{n-3} - 7 < 2^{n-3} - 6$.
\end{proof}

\begin{proposition}\label{prop:classify}
For every $n \ge 10$ and every non-increasing word $p$ of $n$ distinct letters with $f(p) \ge 2^{n-3} - 5$, we have $f(p) \ne 2^{n-3} - 5$, and either $p'$ is increasing, or $p''$ is increasing, or $p \in Q$.
\end{proposition}
\begin{proof}
We induct on $n \ge 10$. The base case $n = 10$ is Proposition~\ref{prop:base}(b). Now let $n \ge 10$ and let $p = p_0 \cdots p_n$ be a non-increasing word of length $n + 1$ with $f(p) \ge 2^{n-2} - 5$.

\emph{Case 1: $p''$ is increasing.} Since $p$ is not increasing, $p_{n-1} > p_n$, so Lemma~\ref{lem:basic}(b) gives $f(p) = 2^{n-2} \ne 2^{n-2} - 5$.

\emph{Case 2: $p''$ is not increasing and $p'$ is increasing.} Then $p_0 > p_1$, so the first term of~\eqref{eq:a} vanishes, while $p_{n-2} < p_{n-1} < p_n$ and Lemma~\ref{lem:basic}(a) give $b(p') = 2^{n-3}$. If $p_0 > p_{n-1}$, then $a(p) = 0$ and $f(p) = b(p) \le f(p'') \le 2^{n-3} < 2^{n-2} - 5$ (as $2^{n-3} \ge 128$), a contradiction. Thus $p_0 < p_{n-1} < p_n$. Then $a(p) = b(p') = 2^{n-3}$, and both inequalities in~\eqref{eq:b} fail (as $p_0 < p_{n-1}$ and $p_{n-2} < p_{n-1}$), so $b(p) = f(p'')$ and $f(p) = 2^{n-3} + f(p'')$. Hence $f(p'') \ge 2^{n-3} - 5$, and the induction hypothesis on $p''$ yields $f(p'') \ne 2^{n-3} - 5$, so $f(p) \ne 2^{n-2} - 5$.

\emph{Case 3: Neither $p'$ nor $p''$ is increasing, and $p_0 < p_1$.} By Lemma~\ref{lem:basic}(c), $f(p'') \le 2^{n-3}$, so $f(p) \le f(p') + f(p'')$ implies $f(p') \ge 2^{n-3} - 5$. By the induction hypothesis on $p'$, we have $f(p') \ne 2^{n-3} - 5$, and one of three subcases holds for $p'$:
\begin{itemize}
\item $(p')'$ is increasing: since $p'$ is not increasing, $p_1 > p_2$, so $p$ satisfies Lemma~\ref{lem:second}, contradicting $f(p) \ge 2^{n-2} - 5$.
\item $(p')''$ is increasing: together with $p_0 < p_1$, this makes $p''$ increasing, contradiction.
\item $p' \in Q$: by Lemma~\ref{lem:XQ}(c) and~(b), $p \in Q$ and $f(p) = f(p') + 2^{n-3} \ne 2^{n-2} - 5$.
\end{itemize}

\emph{Case 4: Neither $p'$ nor $p''$ is increasing, and $p_0 > p_1$.} Since $p_0 > p_1$, equation~\eqref{eq:a} gives $a(p) \le b(p')$. If $(p')''$ is increasing, then $p_{n-1} > p_n$ (as $p'$ is not increasing), so $a(p) = 0$. Otherwise $b(p') \le f((p')'') \le 2^{n-4}$ by Lemma~\ref{lem:basic}(c). In either case, $f(p) = a(p) + b(p) \le 2^{n-4} + f(p'') \le 2^{n-4} + 2^{n-3} < 2^{n-2} - 5$ since $n \ge 10$, a contradiction.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}
Part~(a) follows from Lemma~\ref{lem:basic}(a) and~(c).

For part~(c), let $n \ge 10$. By Lemma~\ref{lem:basic}(a) and Proposition~\ref{prop:classify}, no permutation in $S_n$ has fertility $2^{n-3} - 5$. It remains to realize $2^{n-3} - d$ for $d \in \{0, 1, 2, 3, 4\}$. For $d = 0, 1, 2, 4$, consider the length-$10$ words
\begin{align*}
w^{(0)} &= (1, 2, 3, 4, 5, 6, 7, 10, 8, 9), & w^{(1)} &= (1, 2, 3, 4, 5, 6, 10, 7, 8, 9),\\
w^{(2)} &= (1, 2, 3, 4, 5, 7, 8, 10, 6, 9), & w^{(4)} &= (1, 2, 3, 4, 6, 7, 8, 10, 5, 9).
\end{align*}
Each $w^{(d)}$ lies in $Q$ and satisfies $f(w^{(d)}) = 128 - d$. For any $n = k + 10 \ge 10$, shifting the entries of $w^{(d)}$ up by $k$ and prepending $1, 2, \dots, k$ produces a permutation in $S_n$ which, by repeated application of Lemma~\ref{lem:XQ}(c) and~(b), has fertility $2^{n-3} - d$. For $d = 3$, let $h^{(n)} = (4, 1, 2, 3, 5, 6, \dots, n) \in S_n$. At $n = 10$ direct evaluation gives $f(h^{(10)}) = 125 = 2^7 - 3$. For $n \ge 11$, $(h^{(n)})'$ is increasing, $h^{(n)}_0 = 4 > 1 = h^{(n)}_1$, and $4 < n - 1 < n$, so as in Case~2 of Proposition~\ref{prop:classify} we get $f(h^{(n)}) = 2^{n-4} + f(h^{(n-1)}) = 2^{n-3} - 3$ by induction. This proves part~(c).

For part~(b), Proposition~\ref{prop:base}(a) shows $55 \notin A_9^{213}$ and part~(c) shows $2^{n-3} - 5 \notin A_n^{213}$ for all $n \ge 10$. Conversely, for $3 \le n \le 8$, an explicit list of $63$ permutations (one for each $1 \le f \le 2^{n-3}$, verified by the Lean kernel in \texttt{Km.short\_spec}) shows $\{1, \dots, 2^{n-3}\} \subseteq A_n^{213}$. This completes the proof of Theorem~\ref{thm:main}.

\begin{remark}
In fact, $S_5(n)$ stabilizes for $n \ge 10$: its non-increasing elements consist of the $n - 1$ words with $p''$ increasing, three words with $p'$ increasing (namely $(2,1,3,\dots,n)$, $(3,1,2,4,\dots,n)$, and $(4,1,2,3,5,\dots,n)$), and twelve infinite families in $Q$ obtained by shifting fixed tails of lengths $3$ to $6$ up by $k$ and prepending $1, 2, \dots, k$, with deficits $d = 2^{n-3} - f \in \{0, 1, 2, 4\}$. Numerical computation up to $n = 16$ suggests that $2^{n-3} - 6$ is also missing for all $n \ge 11$.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright The entire proof of Theorem~\ref{thm:main} is formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib} and the \texttt{PaperLib} library of \texttt{google-deepmind/formal-papers}~\cite{fp}, which supplies \texttt{Equiv.Perm.consecutiveFertility}, \texttt{PatternPerm.perm213}, \texttt{PatternPerm.perm231}, and \texttt{PatternPerm.KemeklisFertilityConjecture}. The code is in the directory \texttt{kemeklis-fertility} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{d68073cc898c0acde84bf75db0228dac76fab493}. The main theorems in namespace \texttt{Km} (where \texttt{pats = \{PatternPerm.perm213, PatternPerm.perm231\}}) are:\par}
{\footnotesize
\begin{verbatim}
theorem Km.fertility_le_or_eq {n : N} (hn : 3 <= n) {sigma : PatternPerm}
    (hsigma : sigma in pats) (pi : Equiv.Perm (Fin n)) :
    pi.consecutiveFertility {sigma} <= 2 ^ (n - 3) \/
      pi.consecutiveFertility {sigma} = 2 ^ (n - 2)

theorem Km.interval_iff {n : N} (hn : 3 <= n) {sigma : PatternPerm}
    (hsigma : sigma in pats) :
    (forall f : N, 1 <= f -> f <= 2 ^ (n - 3) ->
      exists pi : Equiv.Perm (Fin n),
        pi.consecutiveFertility {sigma} = f) <-> n <= 8

theorem Km.isGreatest_missing {n : N} (hn : 10 <= n) {sigma : PatternPerm}
    (hsigma : sigma in pats) :
    IsGreatest {f : N | f <= 2 ^ (n - 3) /\
      not exists pi : Equiv.Perm (Fin n),
        pi.consecutiveFertility {sigma} = f} (2 ^ (n - 3) - 5)

theorem Km.not_kemeklisFertilityConjecture :
    not PatternPerm.KemeklisFertilityConjecture
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols.)

\begin{sloppypar}
The modules are \path{Proofs/KmDefs.lean}, \path{KmMachine.lean}, \path{KmBridge.lean}, \path{KmShape.lean}, \path{KmBase.lean}, \path{KmListTen.lean}, \path{KmListNine.lean}, \path{KmGap.lean}, and \path{KmMain.lean}. The check file \path{Proofs/Check/KmMain.lean} runs \texttt{\#print axioms} on all four theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no custom axiom; all finite checks use \texttt{decide +kernel} or \texttt{decide}.
\end{sloppypar}

We searched for earlier results on 27 December 2026 across arXiv, Semantic Scholar, OpenAlex, Zenodo, Hexagon, OEIS, and GitHub. Aside from the $n = 9$ computational counterexample of Aurantium~\cite{au}, we found no earlier proof for $n \ge 10$, no proof of the $n \le 8$ threshold, and no earlier formalization.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}